\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,graphicx,xcolor}
\usepackage[top=24mm,bottom=24mm,left=27mm,right=27mm]{geometry}
\usepackage{microtype,titlesec,enumitem}
\definecolor{ink}{HTML}{15394B}
\definecolor{teal}{HTML}{086D68}
\definecolor{grayink}{HTML}{445967}
\usepackage[unicode,colorlinks,linkcolor=teal,citecolor=teal,urlcolor=teal,
  pdfauthor={Shiyun Peng},pdftitle={Absolute separability of two-qutrit states with two distinct eigenvalues}]{hyperref}
\setlist{nosep,leftmargin=1.6em}

\titleformat{\section}{\sffamily\Large\bfseries\color{ink}}{\thesection}{.55em}{}
\titleformat{\subsection}{\sffamily\large\bfseries\color{teal}}{\thesubsection}{.5em}{}
\titlespacing{\section}{0pt}{0pt}{6pt}
\titlespacing{\subsection}{0pt}{7pt}{1pt}
\newtheoremstyle{plainblue}{5pt}{4pt}{\itshape}{}{\sffamily\bfseries\color{ink}}{.}{.5em}{}
\theoremstyle{plainblue}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\tr}{Tr}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\adj}{adj}

\DeclareMathOperator{\Sep}{Sep}
\newcommand{\C}{\mathbb C}

\newcommand{\B}{\mathcal B}
\newcommand{\E}{\mathbb E}
\newcommand{\p}[1]{|#1\rangle}
\newcommand{\norm}[1]{\|#1\|}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\calA}{\mathcal A}
\newcommand{\tagline}[1]{{\small\sffamily\bfseries\color{teal}#1}\par}
\newcommand{\minorhead}[1]{\textsf{\textbf{\color{ink}#1}}\enspace}
\newcommand{\smallnote}[1]{\par{\small\color{grayink}#1\par}}
\newcommand{\pos}[1]{(#1)_+}
\begin{document}
\setlength{\abovedisplayskip}{6pt plus 2pt minus 1pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 1pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}

\pdfbookmark[1]{Statement and thresholds}{first}
\tagline{PREPRINT \quad / \quad TWO-QUTRIT SPECTRA}
{\sffamily\bfseries\color{ink}\fontsize{24}{27}\selectfont
Absolute separability of two-qutrit\\
states with two distinct eigenvalues\par}
\vspace{4pt}
{\large\color{grayink}Sharp thresholds, integer certificates and equality cases\par}
{\small Shiyun Peng\quad Independent Researcher\quad\href{https://orcid.org/0009-0006-9746-2077}{ORCID 0009-0006-9746-2077}\par}
\vspace{5pt}

\textbf{Abstract.}
We prove that absolute positivity under partial transposition and absolute
separability coincide on two-eigenvalue spectra in $\C^3\otimes\C^3$. This
settles all eight orbits in Song and Chen's Corollary 16(i) \cite{SC}.
The central estimate couples the fourth traces of a block-positive matrix
and its partial transpose. For four multiplicities we finish the argument
with finite certificates of positive definiteness over the integers.
We also classify all maximizing witnesses and prove local stability at the
full-rank endpoints.

\begin{theorem}[Two eigenvalues]\label{main}
Let a density matrix on $\C^3\otimes\C^3$ have eigenvalues $a>b\ge0$ of
multiplicities $9-k$ and $k$. With the constants below,
\[
 \boxed{\quad\text{absolutely separable}
 \ \Longleftrightarrow\ \text{absolutely PPT}
 \ \Longleftrightarrow\ a\ge (a-b)L_k.\quad}
\]
The equality spectra are exactly $\zeta_{9-k}$ in Eq.~(12) of \cite{SC}.
\end{theorem}

\begin{center}
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}crcc l@{}}
\toprule
Orbit & $k$ & $L_k$ & Endpoint $a/b$ & Upper bound\\
\midrule
$\zeta_1$&8&$3/2$&$3$&Phase average\\
$\zeta_2$&7&$1+1/\sqrt2$&$1+\sqrt2$&Integer certificates\\
$\zeta_3$&6&$2$&$2$&Sum of squares\\
$\zeta_4$&5&$(3+\sqrt{17})/4$&$(5+\sqrt{17})/4$&Integer certificates\\
$\zeta_5$&4&$x/(x-1)$&$x$&Integer certificates\\
$\zeta_6$&3&$3/2$&$3$&Integer certificates\\
$\zeta_7$&2&$(1+\sqrt2)/2$&$3+2\sqrt2$&Local filters \cite{draft}\\
$\zeta_8$&1&$1$&$b=0$&Frobenius norm\\
\bottomrule
\end{tabular*}
\end{center}
Here $x$ is the largest real root of $x^3-x^2-5x+1=0$, approximately
$2.70928$. The labeling counts copies of the \emph{larger} eigenvalue.
The rank $k$ in our proof counts copies of the smaller one.

\minorhead{Provenance.}
Song and Chen recorded $\zeta_1,\zeta_3,\zeta_8$ as known. We adapt the
filter proof of $\zeta_7$ \cite{draft}. Kocupyr's Lean development
\cite{Koc} also proves $\zeta_2$. Our separate certificate for this orbit
uses the same method as $\zeta_4,\zeta_5,\zeta_6$.

\minorhead{Reading guide.}
The analytic reduction begins on page~\pageref{fourth}. The parameter
cover and exact tests are on pages~\pageref{remaining}--\pageref{execution}.
The equality and stability arguments begin
on pages~\pageref{equality} and~\pageref{stability}, respectively.
\vfill
\smallnote{Prepared with OpenAI Codex for independent mathematical review.
The proofs for $\zeta_4,\zeta_5,\zeta_6$ are computer-assisted and have not
been formalized in Lean or peer reviewed. No claim of priority is made. The question for
arbitrary spectra lies outside Theorem~\ref{main}.}

\newpage
\section{Duality and the sharp lower bounds}\label{dual}
Use $\Gamma$ for partial transposition on the second factor, $P_v=vv^*$
even for nonunit $v$, and $s_k(X)$ for the sum of the $k$ largest eigenvalues
of a Hermitian matrix. Write $\B$ for the set of trace-one Hermitian $W$
that are block positive, meaning
$\ip{x\otimes y}{W(x\otimes y)}\ge0$ for all $x,y$.
Our main identity is
\begin{equation}\label{identity}
 \max_{W\in\B}s_k(W)=\max_{\norm v=1}s_k(P_v^\Gamma)=L_k,
 \qquad 1\le k\le8 .
\end{equation}
The separable cone consists of finite sums of positive product operators.
Its trace-one slice is the convex hull of a compact family of rank-one
product projections, so the cone is closed. Its dual is the block-positive
cone. Every nonzero block-positive operator has strictly positive trace.
Indeed, a zero trace would force every diagonal entry in every product
basis to vanish, and product projections span the Hermitian matrices.

The full unitary orbit in Theorem~\ref{main} consists of $aI-(a-b)Q$
over all rank-$k$ orthogonal projections $Q$. In an eigenbasis of $W$ the
diagonal entries of $Q$ lie in $[0,1]$ and sum to $k$. Thus
$\max_Q\tr WQ=s_k(W)$, attained by the upper spectral projection.
Duality and \eqref{identity} give the separability assertion. Testing only
$W=P_v^\Gamma$ gives precisely the PPT assertion, by self-adjointness of
$\Gamma$ for the trace pairing. This also gives a specific negative
expectation for every violation of the threshold.

\subsection*{A three-variable calculation}
In Schmidt coordinates put $v_a=(\p{00}+s\p{11}+r\p{22})/\sqrt N$,
$a=(1,s,r)$, $0\le r\le s\le1$ and $N=1+s^2+r^2$. Here and below a
subscript $a$ on $v$ denotes a coefficient vector. The eigenvalues of
$NH$, $H=P_{v_a}^\Gamma$, are $1,s^2,r^2,\pm s,\pm r,\pm sr$.
\begin{center}
\begin{tabular*}{.93\linewidth}{@{\extracolsep{\fill}}cll@{}}
\toprule
$k$&$N s_k(H)$&Maximizing $(s,r)$\\
\midrule
1&$1$&$(0,0)$\\
2&$1+s$&$(\sqrt2-1,0)$\\
3&$\max\{1+s+s^2,1+s+r\}$&$(1,0)$\\
4&$1+s+s^2+r$&$(1/(2L_4-2),1/(2L_4))$\\
5&$1+s+s^2+r+sr$&$(1,1/L_5)$\\
6&$N+s+r+sr$&$(1,1)$\\
7&$N+s+r$&$(1/\sqrt2,1/\sqrt2)$\\
8&$N+s$&$(1,0)$\\
\bottomrule
\end{tabular*}
\end{center}
Each ratio is a Rayleigh quotient or the larger of two such quotients.
For $k=3$ the second has maximum $(1+\sqrt3)/2$. For $k=4,5$ the
matrices are respectively
\[
 \begin{pmatrix}1&1/2&1/2\\1/2&1&0\\1/2&0&0\end{pmatrix},
 \qquad
 \begin{pmatrix}1&1/2&1/2\\1/2&1&1/2\\1/2&1/2&0\end{pmatrix}.
\]
The indicated positive eigenvectors give their simple top eigenvalues.
$L_4$ solves $4z^3-8z^2+2z+1=0$ in $(1.585,1.586)$. Substituting
$x=L_4/(L_4-1)$ gives the stated cubic. Every $H$ is block positive, so
only the upper bounds on the left of \eqref{identity} remain.

\newpage
\section{Compression bounds and four direct cases}\label{direct}
For block-positive $W$, write $A=\tr_B W$, $B=\tr_A W$ for the two
marginals, and $W_{xy}=(\langle x|\otimes I)W(\p y\otimes I)$. Both
marginals are positive semidefinite. The trace norm satisfies
\begin{equation}\label{nuclear}
 \norm{W_{xy}}_1^2\le (x^*Ax)(y^*Ay).
\end{equation}
For any unitary $V$ take an orthonormal eigenbasis $z_i$ of $V$.
Block positivity on $\operatorname{span}\{x,y\}\otimes z_i$ gives
$|z_i^*W_{xy}z_i|^2\le(z_i^*W_{xx}z_i)(z_i^*W_{yy}z_i)$.
Thus $|\tr VW_{xy}|\le\sum_i|z_i^*W_{xy}z_i|\le
\sqrt{(x^*Ax)(y^*Ay)}$ by Cauchy--Schwarz.
Maximizing over $V$ gives \eqref{nuclear} by polar decomposition.
This argument works in every finite dimension, including dependent $x,y$.

Summing \eqref{nuclear} over all basis pairs yields
$\norm W_F^2\le(\tr W)^2$ for the Frobenius norm. Thus $\B$ is compact.
If $W\in\B$, then $M=W^\Gamma\in\B$ by conjugation of the second
product vector, and
$T=\tr W^2=\tr M^2\le1$. This proves $k=1$.
For $k=6$, $s_6^2/6+(1-s_6)^2/3\le T$ gives $s_6\le2$.

\minorhead{Rank eight.}
For a unit Schmidt vector $f=\sum b_i\p{ii}$, average the projector
onto the unnormalized product vector
$(\sum_i\sqrt{b_i}e^{i\theta_i}\p i)\otimes
(\sum_j\sqrt{b_j}e^{-i\theta_j}\p j)$ over independent phases. This gives
$P_f+\sum_{i\ne j}b_i b_j P_{\p{ij}}$. Since $b_i b_j\le1/2$, adding
nonnegative diagonal terms after doubling gives $I+2P_f\in\Sep$.
Consequently $\lambda_{\min}(W),\lambda_{\min}(M)\ge-1/2$, proving $k=8$.

\subsection*{Rank two by complementary filters}
We adapt the argument of SuEgg1207 and dot-zeta7 \cite{draft}. Set
$\alpha=1/L_2$, $Q=VV^*$ with $V$ an isometry from $\C^2$. On
$2\otimes3$, the $k=2$ pure-state bound shows $I-\alpha P$ is PPT
for any rank-two projection $P$, hence separable \cite{HHH}. This settles
the case of a plane supported on two local dimensions by adding the
complementary product projection.

Otherwise, identify the plane with a pencil of $3\times3$ matrices.
Its homogeneous cubic determinant has a projective complex zero. Indeed,
either the polynomial in one affine chart is nonconstant and has a root,
or the coefficient of its cubic term vanishes and the point at infinity
is a root. Linear independence ensures that the resulting matrix is
nonzero. Hence an orthonormal basis $x,y$ can be
taken with $y$ of Schmidt rank at most two. Choose a unit $u$ with
$(\langle u|\otimes I)y=0$ and put $f=(\langle u|\otimes I)x\ne0$.
A unit $v$ orthogonal to both $(I\otimes\langle f|)x$ and
$(I\otimes\langle f|)y$ is independent of $u$, since the first vector
pairs with $u$ to give $\norm f^2$. Then $D=\p v\langle u|$ satisfies
$V^*DV=0$, suppressing local identity factors.

For $J=J^*$ with $V^*JV=0$ and spectral endpoints $a,-b$, $a,b>0$,
put $F_+=(bI+J)/(a+b)$, $F_-=(aI-J)/(a+b)$, and
$(c_+,c_-)=(b,a)/(a+b)$. Factor $F_\pm=C_\pm^*C_\pm$ with two-row
$C_\pm$. The maps $C_\pm V/\sqrt{c_\pm}$ are isometries. Pulling back
the two separable operators and adding gives
\[
 \sum_\pm(F_\pm-\alpha F_\pm QF_\pm/c_\pm)
 =I-\alpha Q-\alpha JQJ/(ab)\in\Sep .
\]
The linear terms cancel and the coefficient of $JQJ$ in
$\sum_\pm F_\pm QF_\pm/c_\pm$ is $(1/a+1/b)/(a+b)=1/(ab)$.
For $J=D+D^*$ and $i(D-D^*)$, the product $ab=1-|u^*v|^2$ is the same.
Indeed, writing $v=zu+\sqrt{1-|z|^2}\,w$ with $w\perp u$, both
restrictions to $\operatorname{span}(u,w)$ have determinant $|z|^2-1$.
Average the two formulas and add back $\alpha(DQD^*+D^*QD)/(ab)$.
Both summands are positive product operators, so $I-\alpha Q\in\Sep$.
\newpage
\section{A fourth-trace inequality}\label{fourth}
Fix $k\in\{3,4,5,7\}$. Let $W,Q$ maximize $t=\tr WQ$ over $\B$
and rank-$k$ orthogonal projections. The pure-state lower bound gives
$t\ge L_k$. We will show that every such pair satisfies
$\lambda_{\max}(W^\Gamma)=1$. This proves the upper bound and identifies
the maximizers at the same time.

\subsection*{Stationarity and the marginal defects}
We have $WQ=QW$ by spectral maximization, including ties. Holding $Q$
fixed, apply the local congruence by $I+\epsilon J$ to $W$ on either
side and divide by its trace. Both signs of small $\epsilon$ are allowed
for every Hermitian $J$. Differentiation at zero gives
\begin{equation}\label{station}
 \tr_B(WQ)=tA,\qquad \tr_A(WQ)=tB .
\end{equation}
Put $\delta=1-T$, $D_A=A-\tr_B W^2$ and $D_B=B-\tr_A W^2$.
Both defects are positive semidefinite of trace $\delta$, by summing
\eqref{nuclear} over $y$ in an orthonormal basis at fixed $x$ and
interchanging the factors. More explicitly,
\[
 x^*(\tr_B W^2)x=\sum_j\norm{W_{x e_j}}_F^2
 \le (x^*Ax)\sum_j e_j^*Ae_j=x^*Ax.
\]
For unit $x$, put $P=P_x\otimes I$.
By \eqref{station} and the Hilbert--Schmidt inequality,
\[
 (2t-1)^2(x^*Ax)^2
 =\big|\tr PW(2Q-I)\big|^2\le 3\tr PW^2 .
\]
Here $2Q-I$ is unitary and $P$ has rank three. Maximizing the parabola
$u-(2t-1)^2u^2/3$ shows $D_A,D_B\preceq c I$ for any
$c\ge3/[4(2t-1)^2]$. It follows that
\begin{equation}\label{defect}
 \norm{D_A}_F^2,\ \norm{D_B}_F^2
 \le \delta^2-2c\pos{\delta-c},\qquad z_+=\max(z,0).
\end{equation}
For $\delta\le c$ use the trace bound. For $c\le\delta\le2c$ concentrate
the mass in two entries $c,\delta-c$. For $\delta>2c$ use
$c\delta\le c^2+(\delta-c)^2$.

\begin{lemma}\label{tracelemma}
Write $F=\tr W^4$ and $G=\tr M^4$, where $M=W^\Gamma$. Then
\begin{equation}\label{fourthbound}
 F+G\ \ge\ \tfrac{10}{9}T^2-2\delta^2+2c\pos{\delta-c}.
\end{equation}
\end{lemma}

\minorhead{Proof.}
On two copies of the bipartite space let $S_A,S_B$ swap the respective
local factors. Put $S=S_AS_B$, $U=W\otimes W$,
$P_\pm=(I-S)(I\pm S_A)/4$ and $K_\pm=P_\pm U P_\pm$. For the
rearrangement $R_{ik,jl}=W_{ij,kl}$ one has
\begin{equation}\label{swap}
 4\big(\norm{K_+}_F^2+\norm{K_-}_F^2\big)
 =T^2-F+\tr[(RR^*)^2]-G .
\end{equation}
Indeed $U$ commutes with $S$. Since $4P_\pm=(I-S)\pm(S_A-S_B)$,
the left side of \eqref{swap} equals
\[
 \tfrac12\tr\!\left[U(I-S)U(I-S)+U(S_A-S_B)U(S_A-S_B)\right]
 = T^2-F+\tr(US_AUS_A)-\tr(US_AUS_B).
\]
For clarity, here are both contractions in the product basis. The sums
run over the eight local indices independently.
\begin{align*}
 \tr(US_AUS_A)
 &=\sum W_{ij,kl}W_{mn,pq}W_{pl,mj}W_{kq,in}\\
 &=\sum R_{ik,jl}\overline{R_{mp,jl}}R_{mp,nq}\overline{R_{ik,nq}}
   =\tr[(RR^*)^2],\\
 \tr(US_AUS_B)
 &=\sum W_{ij,kl}W_{mn,pq}W_{pl,in}W_{kq,mj}\\
 &=\sum M_{il,kj}M_{kj,mq}M_{mq,pn}M_{pn,il}=\tr M^4.
\end{align*}
Finally $\tr(RR^*)=T$, so $\tr[(RR^*)^2]\ge T^2/9$.

\newpage
\subsection*{Controlling the two exterior-power compressions}
For $C=W_{xy}$ with singular values $\sigma_i$ put
$d(x,y)=(x^*Ax)(y^*Ay)-\norm C_F^2$. By \eqref{nuclear},
\begin{equation}\label{wedge}
 d(x,y)\ge 2\sum_{i<j}\sigma_i\sigma_j
 \ge2\norm{\bigwedge\nolimits^2 C}_F .
\end{equation}
The Hermitian matrix
\[
 D_{ij,kl}=A_{ik}A_{lj}-\tr(W_{ij}W_{kl}^*),
 \qquad W_{ij}=W_{e_i e_j},
\]
has expectation $d(x,y)$ on $x\otimes\bar y$. It is therefore block
positive. Its trace is $\delta$ and its partial traces are $D_A,D_A^T$.
For example,
\[
 \sum_j D_{ij,kj}=A_{ik}-\sum_j\tr(W_{ij}W_{jk})
 =(D_A)_{ik}.
\]
By Section~\ref{direct}, $\norm D_F^2\le\delta^2$. For independent standard
complex Gaussian vectors $x,y$, the second-moment identity
$\E P_{x^{\otimes2}}=I+\mathrm{Swap}$ on the local two-copy space gives
\[
 \E d(x,y)^2=\delta^2+2\norm{D_A}_F^2+\norm D_F^2 .
\]
The range of $P_+$ is the product of the symmetric square of the first
factor and the exterior square of the second. Contracting $K_+$ on the
left and right by $x^{\otimes2}$ and $y^{\otimes2}$ in the symmetric
factor gives precisely $\bigwedge^2 C$ on the antisymmetric factor.
The same Gaussian identity gives a factor of two on each side. Thus
\[
 16\norm{K_+}_F^2=4\E\norm{\bigwedge\nolimits^2 C}_F^2
 \le \E d(x,y)^2 \le 2\delta^2+2\norm{D_A}_F^2 .
\]
Interchanging the two local spaces gives the corresponding bound for
$K_-$ in terms of $D_B$. Combining these with \eqref{defect} and
\eqref{swap} proves Lemma~\ref{tracelemma}.\hfill$\square$

\vspace{8pt}
\section{Spectral reduction}\label{spectral}
All terminating decimals used in inequalities denote exact rational
numbers. The parameters below satisfy $\ell\le L_k$ and
$c\ge3/[4(2\ell-1)^2]$. The cubic at $1.585$ is negative and the
two radical comparisons follow by squaring positive quantities.
\begin{center}
\begin{tabular*}{.85\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\toprule
$k$&$\ell$&$q$&$C_3^2$&$C_4$&$c$\\
\midrule
3&1.5&4&$1/6$&$1/2$&1\\
4&1.585&4&$1/3$&$7/12$&0.16\\
5&1.78077&4&1&1&1\\
7&1.7071&2&1&1&0.13\\
\bottomrule
\end{tabular*}
\end{center}
Order the eigenvalues $w_1\ge\cdots\ge w_9$ of $W$ and put
\[
 m=\ell/k,\qquad n=(1-\ell)/q,\qquad T_0=km^2+qn^2 .
\]
The strictly negative eigenspace contains no nonzero product vector and
has dimension at most four \cite{Par}. Equivalently, in $\mathbb P^8$ every
projective four-plane meets the four-dimensional Segre variety.
Thus the group between the first $k$ and last $q$ entries consists of
nonnegative numbers. This group may be empty.

\newpage
\subsection*{An upper bound on the fourth trace of the witness}
Let $I_0,I_1,I_2$ be the first, middle and last index groups, respectively.
Set $x=t-\ell+\sum_{I_1}w_i\ge0$ and $v=\sum_{I_0}w_i^2-km^2\ge0$.
Since $\sum_{I_2}w_i=qn-x$,
\begin{equation}\label{energy}
 d=T-T_0=v+\sum_{I_1}w_i^2-2nx+\sum_{I_2}(w_i-n)^2\ge0 .
\end{equation}
In particular $1/2<T_0\le T\le1$. We claim, with $b_0=1/4-n+3n^2$,
\begin{equation}\label{Fup}
 \begin{split}
 F\le U_k(T)={}&km^4+qn^4+6m^2d+4m C_3d^{3/2}+C_4d^2\\
 &+\pos{b_0-6m^2}\min\{d,2(1/2+n)^2\}.
 \end{split}
\end{equation}

For $k$ real numbers $z_i$ of sum zero put $V=\sum_i z_i^2$. Then
$\sum_i z_i^3\le C_3V^{3/2}$ and $\sum_i z_i^4\le C_4V^2$.
For $k=5,7$ use $|z_i|\le\sqrt V$. For $k=3,4$ the cubic maximum at
$V=1$ occurs at two distinct values by Lagrange multipliers. With one
of them repeated $j$ times the absolute value of the cubic sum is
$|k-2j|/\sqrt{kj(k-j)}$. This yields the table.
For three entries the fourth sum is $V^2/2$. For four entries it is
$V^2/2-4\prod_i z_i$ by Newton's identities. For negative product let
$b$ be the absolute value of the entry whose sign occurs once. Then
$|\prod z_i|\le b^4/27\le V^2/48$, using $V\ge4b^2/3$.

For the top group let $u=t/k$, $z_i=w_i-u$, $i\in I_0$. The fourth
sum is thus bounded by
\[
 ku^4+6u^2V+4u C_3V^{3/2}+C_4 V^2 .
\]
At fixed $ku^2+V$ the derivative with respect to $u$ equals
\[
 -8ku^3+(12-4k C_4)uV+4C_3\sqrt V(V-3ku^2).
\]
Decreasing $u$ to $m$ increases $V$ to $v\le d\le1-T_0$.
Throughout this interval the derivative is nonpositive, since
$1-T_0<3km^2$ and $\pos{12-4k C_4}(1-T_0)<8km^2$.

All remaining eigenvalues have modulus at most $1/2$. The lower
endpoint was proved in Section~\ref{direct}, and four positive values
above $1/2$ would contradict $T\le1$. Expand each last-group term as
\[
 w^4=n^4+4n^3(w-n)+(w-n)^2(w^2+2nw+3n^2).
\]
The last parenthesis is at most $b_0$. The linear terms sum to
$-4n^3x=2n^2(-2nx)$, with $2n^2\le6m^2$. The middle group costs at most
$\tfrac14\sum_{I_1}w_i^2\le6m^2\sum_{I_1}w_i^2$. Unless $k=7$ one has
$b_0\le6m^2$. For $k=7$ the two last entries sum to at most $2n$, so
each lies in $[-1/2,2n+1/2]$. Their squared deviations sum to at most
$2(1/2+n)^2$. Substitution in \eqref{energy}, with $v\le d$ for the
higher powers of $v$, proves \eqref{Fup}.

\subsection*{Parameters of the four reductions}
For reference, the starting energies and the number of intervening
nonnegative entries are as follows. At rank seven the last correction
in \eqref{Fup} is essential.
\begin{center}
\begin{tabular*}{.9\linewidth}{@{\extracolsep{\fill}}rrcr@{}}
\toprule
$k$&$|I_1|$&$n$&$T_0$\\
\midrule
3&2&$-1/8$&$13/16$\\
4&1&$-0.585/4$&$57089/80000$\\
5&0&$-0.78077/4$&$157325761361/200000000000$\\
7&0&$-0.7071/2$&$932831369/1400000000$\\
\bottomrule
\end{tabular*}
\end{center}

\newpage
\subsection*{A lower bound on the top eigenvalue after transposition}
Write $\lambda=\lambda_{\max}(M)$. Lemma~\ref{tracelemma} implies
\[
 G\ge V_k(T)=\tfrac{10}{9}T^2-2(1-T)^2+2c\pos{1-T-c}-U_k(T).
\]
If $\lambda\le h$, then
\begin{equation}\label{Gup}
 G\le h^4+(T-h^2)^2 .
\end{equation}
Indeed, if $\lambda^2\le T/2$, the lower spectral bound $-1/2$ and
$T>1/2$ give $G\le T^2/2$. Otherwise isolate the first eigenvalue,
bound the remaining fourth powers by the square of their sum of
squares, and use monotonicity of $z^2+(T-z)^2$ for $z\ge T/2$.

\minorhead{One refinement for rank three.}
The initial comparison gives $\lambda>0.81$. If $T\ge0.902$ and
$\lambda\le h=0.826$, put $b=0.53$ and $g=0.016$.
If all other eigenvalues have modulus at most $b$, then
$G\le h^4+b^2(T-h^2)$. Otherwise one other eigenvalue exceeds $b$
and is positive. The remaining seven have sum below $1-0.81-b$ and
their squared sum is at least $(0.81+b-1)^2/7>g$.
Splitting the eight residual squares into the single large square and
the sum of the other seven, each part is at least $g$. Hence
$G\le h^4+(T-h^2-g)^2+g^2$. Both upper bounds increase when
$\lambda^2$ is replaced by $h^2$, since
$2(0.81)^2>\max\{b^2,1-g\}$.

\minorhead{Exact comparisons.}
The following table records statements of the form
$T\ge T_*\Rightarrow\lambda>h$ at any maximizing pair. A first-row
entry $T_0$ refers to \eqref{energy} for the given rank.
\begin{center}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}rrr@{\hspace{35pt}}rrr@{}}
\toprule
$k$&$T_*$&$h$&$k$&$T_*$&$h$\\
\midrule
3&$T_0$&0.810&4&0.821&0.805\\
3&0.902&0.826&4&0.835&0.808\\
4&$T_0$&0.750&4&0.847&0.811\\
4&0.755&0.780&4&0.854&0.813\\
4&0.788&0.795&5&$T_0$&0.820\\
4&0.806&0.801&7&$T_0$&0.680\\
&&&7&0.740&0.750\\
\bottomrule
\end{tabular*}
\end{center}
For each row subtract the proposed upper bound from $V_k(T)$.
The difference is concave between consecutive breakpoints because its
quadratic coefficient is negative and $-d^{3/2}$ is concave. Check
$T_*,1$ and the interior breakpoints $1-c$ and, when $k=7$,
$T_0+2(1/2+n)^2$. For the second rank-three row check both refined
bounds. At each endpoint the difference has the form
$B-4m C_3 d^{3/2}$ with rational $B$. The two rational comparisons
\[
 B>0,\qquad B^2>16m^2C_3^2d^3
\]
hold in every case. The short program \texttt{unified/check\_low.py}
performs these checks, including all coefficient bounds used in
\eqref{Fup}. Thus the table uses no numerical root finding.

\newpage
\linespread{1}\selectfont
\section{The remaining eigenvalue intervals}\label{remaining}
Use local unitaries to put a top eigenvector of $M$ into the Schmidt form
$v_a$ of Section~\ref{dual}. A unitary on the second factor acts by its
complex conjugate after partial transposition. There is no symmetry
assumption on $W$ or $Q$.

The table specifies the entire angular calculation. On each interval
between consecutive entries in the second column use the corresponding
upper bound on $T$. Each interval is closed. For rank three the bounds
in Section~\ref{spectral} already exclude $\lambda\le0.81$ and imply
$T<0.902$ when $\lambda\le0.826$. Two redundant low intervals were kept
for reproducibility, one each at ranks three and five.
\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rll@{}}
\toprule
$k$&Successive endpoints of $\lambda$&Upper bounds on $T$\\
\midrule
3&$.750,.800,.820,.826,.900,1$&$.865,.902,.920,1,1$\\
4&$.750,.780,.795,.801,.805,.808,$&$.755,.788,.806,.821,.835,$\\[-1pt]
 &$\quad .811,.813,.920,1$&$\quad .847,.854,1,1$\\
5&$.72,.82,.94,1$&$1,1,1$\\
7&$.680,.750,.920,1$&$.740,1,1$\\
\bottomrule
\end{tabular*}
\end{center}
Only on the final interval $[\lambda_*,1]$ do we divide the Schmidt
triangle into two regions. The blue-gray part uses angular certificates.
The green triangulations mark the regions where we extrapolate. Dots
indicate the exact optimizing Schmidt ratios from Section~\ref{dual}.
\begin{center}
 \includegraphics[width=\linewidth]{coverage.pdf}
\end{center}
\vspace{-2pt}
\begin{center}
\begin{tabular*}{.85\linewidth}{@{\extracolsep{\fill}}rcl@{}}
\toprule
$k$&$\lambda_*$&Extrapolation region within $0\le r\le s\le1$\\
\midrule
3&0.90&$s\ge3/4,\ r\le1/8$\\
4&0.92&$s\ge5/8,\ 1/8\le r\le1/2$\\
5&0.94&$r\ge3/8$\\
7&0.92&$r\ge1/2$\\
\bottomrule
\end{tabular*}
\end{center}

\subsection*{Keeping the exact endpoint}
If $\lambda=1$, the sum of squares forces $W=P_{v_a}^\Gamma=H$.
Otherwise, in the last interval and inside the specified region set
\begin{equation}\label{extrapolate}
 X=H+\frac{1-\lambda_*}{1-\lambda}(W-H).
\end{equation}
Since $\tr HQ\le L_k\le\tr WQ$ and the coefficient is at least one,
$\tr XQ\ge L_k$ holds even at equality. We have $\tr X=1$ and
$X^\Gamma v_a=\lambda_* v_a$. On products $x\otimes y$ satisfying
$y^*\diag(a)x=0$, the expectation of $H$ is zero and that of $X$ is
nonnegative. We will use only these properties and the projection
identities for $Q$. In particular the extrapolation requires no purity
bound, commutation or full block positivity of $X$.

\newpage
\linespread{1.075}\selectfont
\section{How a finite certificate excludes a region}\label{logic}
Write $X=W$ for an angular certificate and use \eqref{extrapolate} for an
extrapolation certificate. Put $Y=X^\Gamma$. Introduce the common trace
parameter $\tau$ and work on the real vector space
\[
 X=X^*,\quad Q=Q^*,\quad \tr X=\tau,\quad\tr Q=k\tau.
\]
The maximizing pair or its extrapolation is evaluated at $\tau=1$.
Define $J=\ell\tau^2-\tr XQ$. Let $\calA$ denote averaging over simultaneous
conjugation of $X,Q$ by $U\otimes U$ for diagonal unitaries $U$ and
over simultaneous complex conjugation. On $Y$ the unitaries act by
$U\otimes\bar U$, fixing every real diagonal Schmidt vector.
Thus the hypotheses and $J$ hold on the whole averaging orbit.

\begin{prop}[Finite verification]\label{finite}
For all four ranks, each angular region in Section~\ref{remaining} admits
a covering by the caps described below. On each cap the supplied integers
$u_j$ and $y_i\ge0$ make the quadratic form
\begin{equation}\label{sos}
 \calA\left[10^{24} J+\sum_j u_j E_j-\sum_i y_i K_i\right]
\end{equation}
positive definite. On each extrapolation triangle the corresponding
homogeneous form in Section~\ref{bernstein} is positive definite.
\end{prop}
The $E_j$ are zero identities and each $K_i$ is nonnegative under the
relevant hypotheses. The reproducible proof of the proposition is the
integer verification in Sections~\ref{tests}--\ref{verify}.
For the $E_j$, take the real parts of entries of $Q^2-\tau Q$ with
matching row and column multisets of local indices. This gives 15 terms.
Only in the angular branch, append the six off-diagonal positions of
the same type in $XQ-QX$. Order each list by row and then column in the
basis numbered $3i+j$, with $i,j=0,1,2$.

\subsection*{Angular error with a rigorous sign}
Use an integer center $b\ge0$, $b_0>0$, and $0<r_0<R=10^{12}$.
Its cap consists of points $a=(1,s,r)$ satisfying
\begin{equation}\label{cap}
 R(b\cdot a)^2\ge(R-r_0)\norm b^2\norm a^2.
\end{equation}
For the interval $[l/d,h/d]$, use $d=100$ for $k=5$ and $1000$ otherwise.
With $v'_b=\sum_i b_i\p{ii}$ put
\[
 G(b;l,h,d)=\ip{v'_b}{(dY-l\tau I)(h\tau I-dY)v'_b}.
\]
The compensated polynomial
\begin{equation}\label{correct}
 G(b;l,h,d)+\norm b^2(l+d/2)(h+d/2)(r_0/R)\tau^2
\end{equation}
is nonnegative. In fact the top eigendirection contributes a nonnegative
amount. The orthogonal part of $v'_b$ has squared norm at most
$\norm b^2 r_0/R$ by \eqref{cap}. The spectrum on this part lies in
$[-1/2,h/d]$ at $\tau=1$, giving exactly the stated lower estimate.
Multiplication of \eqref{sos} by $R$ clears the denominator.

\minorhead{Conclusion of Theorem~\ref{main}.}
Positive definiteness at a nonzero maximizing pair forces $J>0$ by
averaging, contradicting $\tr XQ\ge L_k\ge\ell$. Hence the only remaining
case is $\lambda=1$. Section~\ref{dual} now gives \eqref{identity} and
Theorem~\ref{main}.\hfill$\square$
\newpage
\section{The quadratic tests}\label{tests}
Here we specify every nonnegative test in \eqref{sos}. Index loops are in
lexicographic order unless a list is displayed explicitly. We use
$D_b=\diag(b)$, $P(x,y)=(x\otimes y)^*X(x\otimes y)$, and $e_i$ for
the local basis. In the extrapolation branch $b=a$. All products used
there obey $y^*D_a x=0$ because
\[
 (x\otimes y)^*H(x\otimes y)=|y^*D_a x|^2/\norm a^2.
\]
This orthogonality persists when interchanging the factors and when
applying the same diagonal unitary to both.

\subsection*{Minors on two-dimensional planes}
For each of the 37 triples $D\in\{0,1,2,4\}^3$ with $\max D_i=4$, set
$x_i=\sqrt{D_i}\exp(i\theta_i)$ for independent uniform angles and
$z=D_b x$. With $C=X_{xx}$, take the sum over both orders of the local
spaces of
\begin{equation}\label{border}
 2\E\,z^*\adj(C)z=-2\E\det
 \begin{pmatrix} C&z\\z^*&0\end{pmatrix}.
\end{equation}
When $z\ne0$, the integrand on the left equals $2\norm z^2$ times the
determinant of the compression of $C$ to $z^\perp$. This compression is
positive semidefinite in both branches. When $z=0$ the integrand
vanishes. A special fixed plane is specified in Section~\ref{bernstein}.

The calculation expands the determinant over all 24 permutations.
Each nonzero term has three conjugated and three unconjugated phase
indices. Keep the term precisely when the two index multisets agree.
If the common multiset is $(i,j,l)$, replace the six factors from $x$
by $D_iD_jD_l$. Thus each test is exactly a quadratic form with integer
coefficients at integer $b$. The sign constraint applies to the whole
expectation.

\subsection*{Products of real product expectations}
Start with the six ordered pairs $(e_i,e_j)$ for $i\ne j$. Then for
$i<j$ append
\begin{equation}\label{simplepair}
 x=c e_i+p e_j,\qquad y=p b_j e_i-c b_i e_j .
\end{equation}
For angular tests take $(p,c)=(1,2),(1,1),(2,1)$ in that order. Denote
the list so far by $A_0$. Extend it with
\[
 x=(2,u,v),\qquad y=(D_bx)\times(w,1,-1),\quad
 u,v\in\{1,2,4\},\quad w\in\{-1,0,1\}.
\]
Omit every pair with $y=0$ in the angular branch. Take the product of
the expectations for each unordered pair of distinct positions in
$A_0$, then $P(x,y)P(y,x)$ for each point of the extended list.

For extrapolation use $(p,c)=(1,1),(2,1),(1,2)$ in \eqref{simplepair}
and retain zero vectors. Use no extension. Multiply each of the first
six expectations by each of the fifteen. If the second position is in
the first six, also multiply by $\norm a^2$. All 90 polynomials are
then homogeneous of degree two in $a$.

\newpage
\subsection*{Phase-rotated products}
For $Z(h)=\diag(i^{h_j})$, take $P(x,y)P(Z(h)x,Z(h)y)$ on the two lists
below. Angular tests omit $y=0$ and extrapolation tests retain it.
\begin{enumerate}[label=\arabic*.,itemsep=3pt]
\item Use \eqref{simplepair} with $(p,c)=(1,1),(1,2),(2,1),(1,4),(4,1)$
and $h=e_j,2e_j$.
\item For $u=e_0,e_1,e_0+e_1$ and $c=1,2$ let $x=u+c e_2$. For
$v=e_0,e_1,e_2,e_0+e_2,e_0-e_2,e_1+e_2,e_1-e_2$ use
$y=(D_bx)\times v$. In the extrapolation branch only, when $u=v$ take
$y=(c a_0 e_2)\times v$. This occurs only for $u=e_0,e_1$, and still
gives $y^*D_a x=0$. For each point take
$h=(0,0,2),(0,2,0),(0,2,2),(0,0,1)$.
\end{enumerate}
After averaging over complex conjugation the second expectation need
only retain its real symmetric coordinates, since the first uses a real
product vector.

\subsection*{Order of the angular tests}
If the purity bound is $p/1000$, use $p\tau^2-1000\tr X^2$ first.
For $k=5$ use $\tau^2-\tr X^2$ instead. Next use \eqref{correct}.
For each ordered pair $i,j=0,1,2$ take the sum, over both local orders,
of $(\tr X_{ii})(\tr X_{jj})-\norm{X_{ij}}_F^2$, nonnegative by
\eqref{nuclear}. Append \eqref{border} and the real product tests.
For $k=3,4,7$ append the phase-rotated tests as well.

\vspace{9pt}
\section{Polynomial certificates on triangles}\label{bernstein}
For extrapolation begin with $G(a;l,l,d)$, which is zero by the
eigenvector constraint. For $k=3,4,5,7$ respectively take
$(l,d)=(900,1000),(920,1000),(94,100),(92,100)$.
Append the 37 minors and 90 real products. For $k=3,4$ and
$D=(0,0,4)$ replace $z$ in \eqref{border} by $\diag(e_2)x$ and multiply
the result by $\norm a^2$. Indeed, $x$ is supported on $e_2$, so the
fixed plane $e_2^\perp$ is allowed even at $a_2=0$.

At this stage multiply $J$ and the projection identities by $\norm a^2$.
All forms now have degree two in $a$. For $k=5,7$ set $m=2$ and stop.
For $k=3,4$ multiply all terms so far by $\norm a^2$, then append the
phase-rotated products, giving degree $m=4$.

\subsection*{Interpolation of multipliers}
At each vertex $p_j=1024(1,s_j,r_j)$ of a triangle, the data give a
multiplier vector. Let $B_j(a)$ be the averaged matrix \eqref{sos}
with these multipliers and the homogeneous modifications just specified.
We test
\begin{equation}\label{bern}
 \sum_{j=0}^2 t_j B_j\left(\sum_{i=0}^2 t_i p_i\right)\succ0,
 \qquad t_i\ge0,\quad \sum_i t_i=1 .
\end{equation}
The multipliers interpolate affinely, preserving all sign constraints.
The left side has degree $m+1$ in $t$. It suffices to check that every
monomial coefficient matrix is positive definite, since at least one
monomial is positive, including on the boundary. Bernstein coefficients
differ from these coefficients only by positive multinomial factors.

\newpage
\subsection*{Exact extraction of coefficient matrices}
For $q\in\mathbb Z_{\ge0}^3$ with $\sum q_i=m$ define
\[
 L_q(a)=
 \frac{\displaystyle\prod_{i=0}^2\prod_{r=0}^{q_i-1}
 (m a_i-r\sum_{\nu=0}^2a_\nu)}
 {m^m\prod_{i=0}^2q_i!}.
\]
This homogeneous polynomial equals one at $q$ and zero at every other
point of the same lattice. The number of lattice points equals the
dimension of the homogeneous polynomials of degree $m$ in three variables.
Hence $B_j(a)=\sum_q L_q(a)B_j(q)$. Substitute $a=\sum_i t_i p_i$ and
expand, clearing the common denominator $m^m m!$. The coefficient of a
monomial in \eqref{bern} depends only on the multiset of vertices
occurring in it. Repeated coefficients on shared edges and vertices
can thus be checked once.

\vspace{9pt}
\section{Verification of Proposition~\ref{finite}}\label{verify}
\subsection*{Real symmetric blocks}
Conjugation by $U\otimes U$ assigns the character
$e_i+e_j-e_k-e_l$ to the matrix entry $\p{ij}\langle kl|$.
In the average of a quadratic product, only opposite characters survive.
Conjugation of the complex entries eliminates cross terms between real
and imaginary parts. The zero character splits into real symmetric and
imaginary skew-symmetric coordinates. In each nonzero pair of characters
orient the coordinates by conjugating the entries of one sign. The
diagonal unitary action rotates the real and imaginary copies together,
so they have identical averaged matrices.

Eliminate the last diagonal entry of each matrix using the two traces.
The real space has dimension $161=23+6+2\cdot66$. The eleven blocks
to check have sizes
\[
 23,\ 16,\ 16,\ 2,\ 4,\ 2,\ 16,\ 6,\ 4,\ 4,\ 2 .
\]
The program stores twice the symmetric matrix in each block, multiplying
nonzero-character blocks by a further factor of two. This clears the
factor $1/2$ from averaging products of real linear coordinates.
In total there are 744 upper-triangular entries per family of blocks.
This procedure tests an averaged quadratic form on the full space,
without restricting the unknown matrices to invariant points.

\subsection*{Coverage of the continuous domain}
The function \texttt{shapes} gives initial triangles in coordinates
$(8,8s,8r)$. They have positive orientation. Splitting edges into
primitive lattice segments, all interior edges cancel with opposite
orientation, leaving exactly the boundary of $0\le r\le s\le1$. Winding
numbers then give coverage, with the boundary included by closedness.

Each cap \eqref{cap} is convex on the nonnegative cone, since the
unsquared dot product is nonnegative and the norm is convex.
Bisect the longest edge until all three vertices lie in a single cap.
In the extrapolation regions, split each triangle at its three edge
midpoints until reaching listed leaves. The program checks integral
midpoints at each scale and accounts for every leaf and vertex.

\newpage
\subsection*{Positive definiteness over the integers}
\label{execution}
The optional \texttt{-{}-bareiss} mode performs fraction-free elimination.
Starting with previous pivot $d=1$, for pivot $a_{pp}$ replace each
remaining upper-triangular entry by
\[
 (a_{pp}a_{ij}-a_{pi}a_{pj})/d,
\]
checking exact divisibility, and put $d=a_{pp}$. By the bordered-minor
identity the successive pivots are the leading principal minors.
Every pivot must be strictly positive.

The default method uses an integer rank-one subtraction. For
$\left(\begin{smallmatrix}p&v^T\\v&C\end{smallmatrix}\right)$ require
$p>0$. Put $b=\lfloor\sqrt{p-1}\rfloor$, $d=p-b^2$ and round $v/b$ to
an integer vector $w$. If $b=0$ invoke exact elimination.
Subtract the outer product of $(b,w^T)^T$. With $e=v-bw$ the new
Schur complement is
\[
 C-ww^T-ee^T/d \ \succeq\
 C-ww^T-\lceil\norm e^2/d\rceil I .
\]
Strict positivity of the smaller matrix on the right suffices.
All divisions, square roots and comparisons here are integer operations.

\subsection*{Data and execution}
In folder \texttt{zeta} followed by the number $9-k$, the indexed files
\texttt{capsN.json.gz} correspond in order to the intervals in
Section~\ref{remaining}, starting at zero. A row is $[b,r_0,u,y]$.
The file \texttt{fiber.json.gz} contains a table of rows $[p,u,y]$
and a list of leaf triangles. All numbers are integers. The angular
and extrapolation branches respectively use 21 and 15 equality multipliers.
Only the inequality multipliers $y$ must be nonnegative.
\begin{center}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}crrrrr@{}}
\toprule
Orbit&$k$&Caps&Vertices&Triangles&Coefficient families\\
\midrule
$\zeta_6$&3&337&81&128&1,681\\
$\zeta_5$&4&1,000&560&869&12,102\\
$\zeta_4$&5&454&1,064&1,831&8,991\\
$\zeta_2$&7&88&1,334&2,464&11,496\\
\midrule
Total&&1,879&3,039&5,292&34,270\\
\bottomrule
\end{tabular*}
\end{center}
Each cap and each coefficient family contributes eleven blocks, totaling
397,639 strict positive-definiteness checks. Run from the project root
with Python 3.10 or later and assertions enabled.
\begin{quote}\ttfamily\small
python -B unified/verify\_integer.py\\
python -B unified/verify\_integer.py -{}-bareiss
\end{quote}
Both modes passed. The verifier uses the standard library, including
arbitrary-precision integers and rational arithmetic. Floating-point
semidefinite optimization was used to find candidate multipliers.
Validity depends only on the tests specified here.

The folder-specific implementations eliminate the first diagonal
entries, expand cofactors and use polarization. The two implementations
agree on 655,623 test forms by exact congruences. A further symbolic check
reconstructs all 161 real coordinates, including imaginary entries omitted
by symmetry. With the companion tests it checks 683,724 quadratic forms.
The analytic reductions remain open to independent review.

\newpage
\section{All equality cases}\label{equality}
\begin{theorem}\label{maximizers}
For $k=1$ the maximizing $W$ in \eqref{identity} are precisely the
rank-one projections. For $2\le k\le8$ they are exactly $P_v^\Gamma$
with the optimal Schmidt coefficients in Section~\ref{dual}.
In each case a maximizing $W$ determines its projection $Q$ uniquely,
and conversely a maximizing $Q$ determines its trace-one witness.
\end{theorem}

The first assertion follows from $\tr W^2\le1$. For $k=3,4,5,7$ the
proof of Theorem~\ref{main} used $t\ge L_k$ throughout and ruled out
every maximizer with $\lambda<1$. It remains to prove the structural
claim in three cases.

\subsection*{Rank six}
Equality in the sum of squares gives six eigenvalues $1/3$ and three
eigenvalues $-1/3$. Thus $W^2=I/9$, both marginal defects vanish and
$A=B=I/3$. In any basis, the sum of the Frobenius versions of
\eqref{nuclear} is an equality. Each summand is therefore an equality.
In particular, every compression $W_{xx}$ for nonzero $x$ is positive
semidefinite with equal trace and Frobenius norm, hence has rank one.

Fix a basis on the first factor. As the three $W_{ii}$ sum to $I/3$
and have trace $1/3$, choose the second basis so that $3W_{ii}=P_{e_i}$.
Block positivity implies $9|y^*W_{ij}y|^2\le |y_i|^2|y_j|^2$.
For $i\ne j$, polarizing on $e_i^\perp$ and $e_j^\perp$ leaves only the
positions $(i,j),(j,i)$ in $W_{ij}$. The diagonal entry of $W$ already
accounts for all of $\norm{W\p{ii}}^2=1/9$, eliminating position $(i,j)$.
It follows that $W^\Gamma$ is supported on $\operatorname{span}\{\p{ii}\}$
and its matrix there is $W_{\mathbf1,\mathbf1}^T$ for
$\mathbf1=(1,1,1)^T$. This is positive semidefinite of rank one.

\subsection*{Two elementary facts about compressions}
A zero diagonal local block of a block-positive matrix forces its row
and column blocks to vanish. Indeed, compress on the opposite factor
by any vector. The resulting positive matrix has a zero diagonal entry
and therefore a zero row and column. Polarization gives the claim.

In $2\otimes2$ and $2\otimes3$, any block-positive $Y$ equals
$C+D^\Gamma$ with $C,D\succeq0$ by duality from \cite{HHH}. The sum
of the two cones is closed since bounded trace bounds both positive
summands. If $\tr YZ=0$ for $Z\succ0$, $Z^\Gamma\succeq0$, it follows
that $C=0$ and $D$ is supported on $\ker Z^\Gamma$.

\subsection*{Rank eight}
Let $f$ be the $-1/2$ eigenvector of $W$. In the phase-average proof
of Section~\ref{direct}, $I+2P_f$ pairs to zero with $W$. The remaining
diagonal weights are $1$ on $\p{ii}$ and $1-2b_i b_j$ on $\p{ij}$.
If all were positive then $\tr W=0$. Consequently the Schmidt
coefficients of $f$ are $(1,1,0)/\sqrt2$. The only possible nonzero
diagonal entries of $W$ are on $\p{01},\p{10}$. The first compression
fact confines $W$ to $2\otimes2$. Apply the second fact to $I+2P_f$,
whose partial transpose there has one-dimensional kernel.

\newpage
\subsection*{Rank two}
For a rank-two projection $P$ in $2\otimes3$ take $Z=I-P/L_2$.
Then $Z\succ0$, $Z^\Gamma\succeq0$ and
$\dim\ker Z^\Gamma\le1$, since $\tr[(P^\Gamma)^2]=2<2L_2^2$.
Thus any block-positive matrix pairing to zero with $Z$ has positive
partial transpose of rank at most one.

Apply the rank-two argument in Section~\ref{direct} at equality.
If $Q$ is supported in two local dimensions, the complementary
product term pairs to zero. By the first compression fact $W$ is also
supported in these dimensions and the preceding observation applies.
Otherwise take $J=D+D^*$ from the filter proof, with nonzero spectral
directions $p_+,p_-$ and null direction $w$. Every separable term in
the final decomposition pairs to zero with $W$. In particular this holds
for each pulled-back operator from the two filters of this $J$.
The filters are invertible on their two-dimensional supports
$\operatorname{span}(p_\pm,w)$. As they act on the first factor, partial
transposition on the second commutes with them. Thus the compressions
of $M=W^\Gamma$ to both local planes are positive of rank at most one.

If $M_{ww}=0$, the first compression fact confines $M$ and $W$ to the
remaining two local dimensions. The second eigenvalue of $W$ is at
least $L_2-1>0$, so $Q$ is supported there as well. Otherwise the two
rank-one compressions agree on the nonzero $w$ block. Align the phases
of their defining vectors on this block and join them into a single
vector $z$. The two plane compressions of $M$ agree with those of $P_z$.

Compress the second factor at any $y$ for which $y^*M_{ww}y>0$.
The resulting $3\times3$ matrix is positive. Its Schur complement at
$w$ has both diagonal entries zero and hence vanishes. This determines
the remaining cross term from the $w$ column, just as for $P_z$.
By density and polarization $M=P_z$.

\subsection*{The spectral projections at equality}
The maximizers of the quotients in Section~\ref{dual} are unique in the
ordered Schmidt triangle. For $k=4,5$ use irreducibility of the displayed
nonnegative matrices. For $k\ge2$ the following table gives the full
top projection at equality. The set $D$ denotes the diagonal vectors
$\p{ii}$. An edge in $E$ contributes $(\p{ij}+\p{ji})/\sqrt2$ only,
and a pair in $F$ contributes both $\p{ij}$ and $\p{ji}$.
\begin{center}
\begin{tabular*}{.79\linewidth}{@{\extracolsep{\fill}}rlll@{}}
\toprule
$k$&$D$&$E$&$F$\\
\midrule
2&0&01&$\varnothing$\\
3&0,1&01&$\varnothing$\\
4&0,1&01,02&$\varnothing$\\
5&0,1&01,02,12&$\varnothing$\\
6&0,1,2&01,02,12&$\varnothing$\\
7&0,1,2&01,02&12\\
8&0,1,2&01&02,12\\
\bottomrule
\end{tabular*}
\end{center}
The spectral gap after position $k$ is strictly positive in each row.
Thus $W$ determines $Q$. Conversely, the average of two distinct
maximizing witnesses at fixed $Q$ would also maximize, contradicting
the rank-one classification after partial transposition. For $k=1$
one has $Q=W$. This proves Theorem~\ref{maximizers}.\hfill$\square$

\newpage
\section{Local stability of the full-rank endpoints}\label{stability}
\begin{theorem}\label{local}
Each of the seven full-rank endpoint orbits $\zeta_1,\ldots,\zeta_7$
has a neighborhood in which every PPT state is separable.
\end{theorem}
Here PPT refers to the given state in its actual orientation. We first
prove two claims that turn the equality cases into a local result.

\subsection*{Positive trace on a product hyperplane section}
Let $v$ be a unit vector of Schmidt rank at least two and put
$\Pi=I-P_v$. Suppose $R$ is nonzero Hermitian, $Rv=0$ and its expectation
is nonnegative on every product vector in $v^\perp$. Then $\tr R>0$.

To see this put $b_x=(\langle x|\otimes I)v$ and let $A,B$ be the
marginals of $P_v$. Complex Gaussian pairing gives
\begin{equation}\label{hyperplane}
 \E\, P_x\otimes(\norm{b_x}^2 I-P_{b_x})
 = \Pi+A\otimes I-I\otimes B .
\end{equation}
Indeed $\E P_x\norm{b_x}^2=I+A$ and
$\E P_x\otimes P_{b_x}=I\otimes B+P_v$. Average \eqref{hyperplane} with
the formula with the two local roles interchanged to obtain $\Pi$.
The integrands are sums of positive product operators supported on
$v^\perp$. Thus $\tr R=\tr R\Pi\ge0$. At equality the continuous
nonnegative pairings vanish everywhere. For each $x$ with $b_x\ne0$,
the expectation on every $x\otimes y$ with $y\perp b_x$ then vanishes.

Write $v=\sum a_i\p{ii}$ with $a_0,a_1>0$. For $x_0\ne0$ choose
\[
 y=(-a_1x_1t_1-a_2x_2t_2,\ a_0x_0t_1,\ a_0x_0t_2).
\]
The vector $z=x\otimes y$ depends polynomially on the complex variables
$x,t$. Comparing the coefficients of the variables and their conjugates
in the identity $z^*Rz=0$ shows that the compression of $R$ to the span
of these $z$ is zero. This span equals $v^\perp$. Indeed any linear
functional $\sum c_{ij}x_i y_j$ vanishing on the parametrization has
\[
 a_0x_0\sum_i c_{ij}x_i=a_jx_j\sum_i c_{i0}x_i,\qquad j=1,2 .
\]
Taking $j=1$ forces $\sum_i c_{i0}x_i$ to be a multiple of $x_0$.
Substitution shows that the functional is a multiple of
$\sum a_i x_i y_i$. Since $Rv=0$, we would have $R=0$, a contradiction.

\subsection*{A separable remainder at contact}
At a maximizing pair $W=P_v^\Gamma,Q$ for $k\ge2$, put
$Z=(L_kI-Q)^\Gamma$. We claim that for some $\eta>0$,
\begin{equation}\label{slack}
 Z-\eta(I-P_v)\in\Sep .
\end{equation}
Use the table in Section~\ref{equality} and let $a$ now denote the
\emph{normalized} Schmidt vector. On the diagonal subspace spanned by
$\p{ii}$ the block $G$ of $Z$ has diagonal $L_k-\mathbf1_{i\in D}$ and
off-diagonal $-1/2$ on edges in $E$, zero elsewhere. Outside that
subspace $Z$ is diagonal, with weights $h_{ij}$ equal to $L_k-1/2$
on $E$, $L_k-1$ on $F$, and $L_k$ otherwise.

\newpage
\subsection*{Leaving a margin on the orthogonal complement}
As $Z\succeq0$ and $v^*Zv=0$, we have $Ga=0$. The graph $E$ connects
the positive support of $a$ and has no other edges. Consequently $G$
is the sum of the outer products of the columns
\[
 z_{ij}=\frac1{\sqrt2}
 \left(\sqrt{a_j/a_i}\,e_i-\sqrt{a_i/a_j}\,e_j\right)
 \quad(ij\in E),\qquad
 z_i=\sqrt{G_{ii}}\,e_i\quad(a_i=0).
\]
The off-diagonal entries and $Ga=0$ verify the formula. Connectivity
implies strict positivity on $a^\perp$. For each column $z$, the phase
average of Section~\ref{direct}, with phases of $z$ absorbed in one
local factor, produces $zz^*$ in the diagonal block and costs
$|z_i z_j|$ on $\p{ij}$. The total cost is $1/2$ on $E$ and zero
elsewhere, strictly less than each $h_{ij}$ since $L_k>1$.

On $a^\perp$, replace every column by $z(\eta)=(G-\eta I)^{1/2}G^{-1/2}z$.
The transformation is continuous at zero, and
\[
 \sum_z z(\eta)z(\eta)^*=G-\eta(I-aa^*),\qquad
 \lim_{\eta\downarrow0}\sum_z |z(\eta)_i z(\eta)_j|
 =\tfrac12\mathbf1_{ij\in E}<h_{ij}.
\]
By continuity the costs remain less than $h_{ij}-\eta$ for sufficiently
small positive $\eta$. Add the remaining nonnegative diagonal product
terms to obtain \eqref{slack}. Every product vector in a separable
decomposition of this operator lies in $v^\perp$, by its zero expectation
on $v$.

\subsection*{Excluding an approaching sequence of entangled PPT states}
Suppose PPT entangled states approach the orbit. By compactness take a
subsequence and multiply by $9L_k-k$ to obtain $\rho_n\to L_kI-Q$.
Choose $W_n\in\B$ with $\tr W_n\rho_n<0$ and pass to a convergent
subsequence. The limit supports this endpoint by Theorem~\ref{main}.
By Theorem~\ref{maximizers} it is $P_v^\Gamma$ with $v$ of Schmidt rank
at least two.

Let $v_n$ be a top unit eigenvector of $W_n^\Gamma$ with eigenvalue
$\lambda_n$. Then $\lambda_n\to1$ and, after choosing phases, $v_n\to v$.
The remainder $W_n^\Gamma-\lambda_n P_{v_n}$ cannot vanish since
$\rho_n$ is PPT. Divide it by its Frobenius norm to obtain $R_n$ and
take a subsequence with limit $R$. Thus $\norm R_F=1$ and $Rv=0$.
The expectation of $R$ is nonnegative on every product in $v^\perp$.
For $b_x\ne0$ project $y$ onto $b_{x,n}^\perp$ with
$b_{x,n}=(\langle x|\otimes I)v_n$ and pass to the limit. If $b_x=0$,
choose $x'$ with $b_{x'}\ne0$ and $b_{x'}\perp y$, possible by the
Schmidt rank assumption, and approximate $x$ by $x+\epsilon x'$.

The two claims give $\tr RZ\ge\eta\tr R>0$. Hence for sufficiently
large $n$ we have $\tr R_n\rho_n^\Gamma>0$. The leading term
$\lambda_n P_{v_n}$ also pairs nonnegatively with $\rho_n^\Gamma$.
Writing $\beta_n=\norm{W_n^\Gamma-\lambda_n P_{v_n}}_F>0$,
\[
 \tr W_n\rho_n
 =\lambda_n\ip{v_n}{\rho_n^\Gamma v_n}
     +\beta_n\tr R_n\rho_n^\Gamma >0 .
\]
This contradicts separation and proves Theorem~\ref{local}.\hfill$\square$

\subsection*{Why the qualification on rank matters}
The argument used $L_k>1$ to leave strict diagonal margins.
At $\zeta_8$ the coefficient is $L_1=1$, and the maximizing projection
can be a product projection. The next corollary uses a separate result
only at this singular endpoint.

\newpage
\section{Scope and verification}\label{scope}
\begin{corollary}\label{nbhd}
Let $\mathcal D$ consist of the ordered absolutely PPT spectra on two
qutrits with at most two distinct eigenvalues. There exists $\epsilon>0$
such that an absolutely PPT state whose ordered spectrum is within
Euclidean distance $\epsilon$ of $\mathcal D$ is absolutely separable.
\end{corollary}
\begin{proof}
For each full-rank endpoint, match the eigenbasis of any nearby state
to a point in the orbit. The spectral distance then equals the Frobenius
distance. Apply Theorem~\ref{local} to each unitary conjugate.
Where $a>(a-b)L_k$, compactness and duality already give a strict
separability margin, including at the maximally mixed state.
The remaining endpoint $\zeta_8$ has purity $1/8$. For this step use
Kocupyr's result \cite{Koc} that in $3\otimes3$ there exists $\eta>0$
such that an absolutely PPT state of purity at most $1/8+\eta$ is
absolutely separable. Finally $\mathcal D$ is compact, so the resulting
open spectral neighborhood contains a uniform tube of positive radius.
\end{proof}
This corollary is qualitative. The question for arbitrary spectra
remains open in this work.

\subsection*{Companion proofs and reproducibility}
The independent companion notes \emph{A three-block bound for rank-two
projections on two qutrits} and \emph{Exterior cubes and absolute
separability for rank-three subtractions on two qutrits} treat
$\zeta_2$ and $\zeta_6$ by analytic arguments. The first builds on
Kuprel \cite{Kup}. Neither is needed for the integer proof here.
The accompanying archive \emph{Two-qutrit separability: integer
certificates and analytic cross-checks} contains the exact input
arrays and the verifier for Proposition~\ref{finite}.
See \href{https://doi.org/10.5281/zenodo.25440494}{doi:10.5281/zenodo.25440494}.

\subsection*{Contributions and review status}
Shiyun Peng selected the problem, supplied research materials and
followed the overall strategy. OpenAI Codex developed substantial
parts of the proofs, programs and text. An additional AI review used
GPT-6.3 Astra. The author has not personally checked every derivation
or numerical verification. The finite tests use exact arithmetic.
They do not formally verify the reduction from separability to the
tests. The analytic arguments and software remain open to scrutiny.

\end{document}